\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!60!black,citecolor=teal!60!black,urlcolor=blue!60!black}
\hypersetup{pdftitle={A uniform bound for extending partial isometries},pdfauthor={Jesse Silver}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{A uniform bound for extending partial isometries}
\author{Jesse Silver}

\begin{document}
\begin{abstract}
Answering a question of Bubeck, Buchbinder, Coester, and Sellke, we prove
that every $n$-point metric space has a weakly ultrahomogeneous extension
of size bounded in terms of $n$ alone. For each $n$ we select finitely
many integer pseudometrics so that every $n$-point metric is a positive
linear combination of at most $n^3$ of them, each preserving all distance
equalities of the metric. We obtain this decomposition by induction on
the number of strict triangle inequalities. Taking products of the
corresponding extensions gives the uniform bound.
\end{abstract}
\maketitle

\section{The uniform bound}

A \emph{partial isometry} of a metric space $(X,d)$ is a distance-preserving
map $p\colon A\to X$ with $A\subseteq X$. An isometric embedding
$\iota\colon X\hookrightarrow Y$ makes $Y$ a \emph{weakly ultrahomogeneous
extension} of $X$ if every such $p$ admits a bijective isometry $g$ of $Y$
with $g(\iota(x))=\iota(p(x))$ for all $x\in A$.
Equivalently, take a total map $X\to X$ and test distances and agreement
only on $A$. Values off $A$ are arbitrary, so one may use the identity
there, even when $X=\varnothing$.

Solecki and Vershik~\cite{S,V} proved that each finite $X$ has such a
finite extension. In the construction of Hubi\v{c}ka, Kone\v{c}n\'y, and
Ne\v{s}et\v{r}il~\cite{HKN,Tree}, the number of steps for $|X|\ge2$ depends
on the aspect ratio, the largest distance divided by the smallest positive
one. Let $B(n)$ be the supremum over $n$-point spaces of the minimum
extension size. Bubeck et al.~\cite[Open Problem~2 and Section~5]{BBCS}
asked whether this \emph{blow-up} is finite for each $n$.

\begin{theorem}\label{thm:main}
There exists a function $f\colon\mathbb{N}\to\mathbb{N}$ such that for
every $n\ge 0$, every $n$-point metric space has a weakly
ultrahomogeneous extension on at most $f(n)$ points.
\end{theorem}

\begin{figure}[htb]
\centering
\includegraphics[width=0.76\linewidth]{figures/fig1.pdf}
\caption{A six-point extension for $R>1$. Blue edges weigh $1$ and teal edges
weigh $R-1$. Drawn lengths carry no metric information. Shortest paths give
$d(a,b)=1$ and $d(a,c)=d(b,c)=R$. Every partial isometry of the filled
vertices extends by permuting both triangles identically and possibly swapping them.}
\label{fig:fig1}
\end{figure}

Label the prism in Figure~\ref{fig:fig1} by $\{0,1,2\}\times\{0,1\}$
with $a=(0,0)$, $b=(1,0)$ and $c=(2,1)$. Each differing coordinate
must change and need change only once, so for $R>1$
\[
 D((i,j),(i',j'))=\mathbf{1}_{i\ne i'}+(R-1)\mathbf{1}_{j\ne j'}.
\]
On the filled vertices $i=i'$ exactly at distance $0$, and $j=j'$ exactly
at distance $0$ or $1$. Each partial isometry therefore induces two partial
injections. Extend each to a permutation of its coordinate set. Their
product preserves $D$ and extends the given map.

\section{Decomposition and proof of the theorem}

Fix $X=\operatorname{Fin}(n)=\{i\in\mathbb N:i<n\}$. We allow pseudometrics, in which distinct
points may have distance zero. For $t=(x,y,z)\in X^3$ write
\[
 s_d(t)=d(x,y)+d(y,z)-d(x,z),\qquad
 P(d)=\{t\in X^3:s_d(t)>0\}.
\]
We include repeated points, so $s_d(x,y,x)=2d(x,y)$. In particular,
nonnegative slacks imply nonnegative entries for any symmetric matrix
with zero diagonal.

\begin{lemma}\label{lem:decomp}
For every pseudometric $d$ on $X$ there is an integer pseudometric $q$
with $P(q)=P(d)$ preserving all ties of $d$, meaning that
$d(x,y)=d(u,v)$ implies $q(x,y)=q(u,v)$.
If $P(d)\ne\varnothing$, any such $q$ gives $d=cq+r$ with $c>0$
and $r$ a pseudometric preserving all ties of $d$ with $P(r)\subsetneq P(d)$.
\end{lemma}

\begin{proof}
Rounding can destroy tight triangles. We avoid this by subtracting two
rounded multiples with identical carries. Since $P(d)$ is finite, choose
$\lambda>0$ so large that $h=\lambda d$ satisfies $s_h(t)\ge4$ for all
$t\in P(d)$. If $P(d)$ is empty, any $\lambda>0$ works.

For each $k\in\mathbb N$ record the carry on every triple $t=(x,y,z)$,
\[
 C_k(t)=\lfloor kh(x,y)+kh(y,z)\rfloor
 -\lfloor kh(x,y)\rfloor-\lfloor kh(y,z)\rfloor\in\{0,1\}.
\]
Only finitely many records occur, so $C_a=C_b$ for some $a<b$.
Set $q=\lfloor bh\rfloor-\lfloor ah\rfloor$ entrywise.
On a tight triple $h(x,y)+h(y,z)=h(x,z)$, so
$s_q(t)=C_a(t)-C_b(t)=0$.
Each entry of $q$ differs from that of $(b-a)h$ by less than one, hence
\[
 s_q(t)>(b-a)s_h(t)-3>0\qquad(t\in P(d)).
\]
Thus $P(q)=P(d)$. The matrix $q$ preserves ties, is symmetric with
zero diagonal and consequently has nonnegative integer entries.

For $P(d)\ne\varnothing$ put
\[
 c=\min_{t\in P(d)}\frac{s_d(t)}{s_q(t)}>0,\qquad r=d-cq.
\]
Since $s_r=s_d-cs_q$, all slacks remain nonnegative, tight triples
stay tight and a minimizing triple becomes tight. Symmetry, the zero
diagonal and all ties of $d$ persist in $r$.
\end{proof}

\begin{lemma}\label{lem:integer}
Every finite metric space $(S,d)$ with integer distances at most
$D\in\mathbb N$ has a finite weakly ultrahomogeneous extension with
integer distances at most $D$.
\end{lemma}

\begin{proof}
We recall Kone\v{c}n\'y's proof~\cite{KLean}, which also preserves the
maximum size of a unit-distance clique. For $D=0$ there is at most one
point and the identity suffices. For $D=1$ extend any partial isometry
to a permutation by matching the unused points. All permutations preserve
the sole possible positive distance.

Let $D\ge2$. Encode each positive distance by a separate binary relation.
These metric encodings admit finite amalgamation. Glue the two real
metric spaces along their common subspace, using a metric disjoint union
if it is empty. Replacing each distance $t$ by $\min(D,\lceil t\rceil)$
preserves both original metrics and the triangle inequality by
monotonicity and subadditivity.

We need a relational extension in which every labelled configuration
on at most $D$ vertices admits a metric realization preserving its labels.
By the unrestricted faithful coherent EPPA theorem~\cite{Tree,KLean},
the encoding of $S$ has a finite witness for the extension property
for partial automorphisms (EPPA). Apply the restricted tree-like EPPA
theorem to it with $\max(D,2)=D$.

In the resulting finite faithful witness, each induced substructure on
at most $D$ vertices maps homomorphically into a tree amalgam of copies
of the encoding of $S$. The map embeds each irreducible substructure,
one in which every pair of distinct vertices occurs in a relation.
Since the encoding of $S$ is irreducible, finite amalgamation completes
each tree to a $D$-bounded integer metric~\cite{Tree,KLean}. Composing
the maps thus preserves all labels and embeds each irreducible substructure.

On one or two vertices this ensures that labels are loop-free, symmetric
and unique when present. Give unlabelled distinct pairs cost $D$ and take
shortest-path distances. A path shorter than a label $\ell\le D$ would
use only labelled edges and at most $\ell-1$ steps, hence at most $D$
vertices. Their local map preserves the path labels and the endpoint
label, contradicting the triangle inequality. Thus the completed metric
contains $S$ isometrically.

Partial isometries of $S$ are partial automorphisms of its encoding.
Their extensions preserve costs and hence distances. Since $D>1$, no
new unit edges arise, so by faithfulness an automorphism carries any
unit clique into the copy of $S$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
A \emph{witness} for a pseudometric $d$ is a finite metric space $Y$
and a distance-preserving map $\iota\colon X\to Y$ satisfying the same
extension condition as above, allowing coincident images.

Every integer pseudometric $q$ has a witness. Map $x$ to its row
$\pi(x)=q(x,\cdot)$. Two rows coincide exactly when $q(x,y)=0$,
by the triangle inequality and zero diagonal. Choosing representatives
therefore gives a metric on the rows with distance $q(x,y)$ between
$\pi(x)$ and $\pi(y)$. Choose a natural upper bound $D$ for its
distances and apply Lemma~\ref{lem:integer}, regarding the resulting
distances as real.

Let $p\colon A\to X$ be a partial isometry of $q$. Since $p$ preserves
zero distances, $\pi(x)\mapsto\pi(p(x))$ is well defined on $\pi(A)$.
It preserves all row distances and hence is bijective onto its image.
Its extension gives the required isometry for the row map followed by
the embedding.

The ties and $P(d)$ form a pattern on $X^4$ and $X^3$, respectively.
For each of the finitely many realized patterns choose a realization,
an integer representative $q$ from Lemma~\ref{lem:decomp} and a witness
for $q$. Let $K$ be the supremum of these witness sizes. For any $d$
the representative of its pattern preserves its ties and has $P(q)=P(d)$.

We bound witness size for $|P(d)|\le j$ by $k_j$, where
\[
 k_0=1,\qquad k_{j+1}=\max(1,Kk_j).
\]
If $P(d)$ is empty, $s_d(x,y,x)=2d(x,y)$ forces $d=0$ and the constant
map to a singleton suffices at every stage. Otherwise, for
$|P(d)|\le j+1$, Lemma~\ref{lem:decomp} gives $d=cq+r$ with
$|P(r)|\le j$. Take the selected witness $(U,M,i)$ for $q$ and an
inductive witness $(V,N,l)$ for $r$. On $U\times V$ use
\[
 D'((u,v),(u',v'))=cM(u,u')+N(v,v'),\qquad
 \iota(x)=(i(x),l(x)).
\]
Since $c>0$, this is a metric and $\iota$ realizes $d$. Every partial
isometry of $d$ preserves both $q$ and $r$ by preservation of ties.
The product of its extending isometries thus gives a witness of size
at most $Kk_j\le k_{j+1}$.

With $K_n=\max(1,K)$ the recurrence gives $k_j=K_n^j$.
Since $|P(d)|\le n^3$, we may take $f(n)=K_n^{n^3}$, with $f(0)=1$.

For a metric $d$ the witness map into $(Y,\rho)$ is injective.
Put $m=|Y|\le f(n)$ and choose a bijection
$e\colon Y\to\operatorname{Fin}(m)$. Use the metric
$\widehat d(u,v)=\rho(e^{-1}u,e^{-1}v)$ and embedding $e\circ\iota$.
Each extending isometry $g$ becomes $e\circ g\circ e^{-1}$, which
preserves $\widehat d$ and agrees with the prescribed map on the
embedded domain.
\end{proof}

Iterating the reduction expresses $d$ as a sum of at most $n^3$ positive
multiples of the selected integer pseudometrics. Each summand preserves
the original ties because each remainder does. This proves finiteness
without determining the growth rate of $B(n)$.

The reduction and theorem were verified in Lean~4 using Mat\v{e}j
Kone\v{c}n\'y's formalization~\cite{KLean} of the integer case.

\end{document}